\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,microtype}
\usepackage[margin=.89in]{geometry}
\microtypesetup{expansion=false}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{liresult}{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\FPdim}{FPdim}

\DeclareMathOperator{\Rep}{Rep}

\DeclareMathOperator{\Ad}{Ad}
\renewcommand{\Vec}{\operatorname{Vec}}

\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}

\numberwithin{equation}{section}
\allowdisplaybreaks
\definecolor{ink}{RGB}{13,67,115}
\usepackage[colorlinks=true,allcolors=ink,linktoc=page]{hyperref}
\hypersetup{pdftitle={Grothendieck rings of complex fusion categories: rank 3},
 pdfauthor={Sébastien Palcoux},
 pdfsubject={AI-assisted. Complete human verification is pending.}}
\title[Grothendieck rings of rank 3]{Grothendieck rings of complex fusion categories: rank 3}
\author{S\'ebastien Palcoux}
\address{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}
\email{sebastienpalcoux@gmail.com}
\date{}
\dedicatory{\normalfont\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript. Complete human verification is pending.}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\begin{document}
\begin{abstract}
Every complex fusion category of rank three has a pseudo-unitary
Galois conjugate. We use spherical descent and two twist moments
to recover all five
Grothendieck rings. The sharp Frobenius--Perron dimension bound is
$6+2\sqrt3$, attained only by the $E_6$ ring. The unit coefficient
of the sum of fourth powers of the basis elements decides
categorifiability and identifies each realized ring.
\end{abstract}
\maketitle
\begingroup\makeatletter
\renewcommand{\l@section}{\@tocline{1}{0pt}{0pt}{2.1em}{}}
\makeatother\setcounter{tocdepth}{1}\small
\tableofcontents
\endgroup

\section{The five rings}
We work over $\C$ and use the simple basis of the Grothendieck
ring \cite{EGNO}. Let $W_j=\sum_U U^j$ over this basis and let
$\tau$ extract the unit coefficient. For self-dual simple classes
$\one,X,Y$ write $K(a,b,m,n)$, with $a,b,m,n\in\Z_{\ge0}$, for the rules
\begin{equation}\label{rules}
 X^2=\one+mX+aY,\qquad XY=aX+bY,\qquad
 Y^2=\one+bX+nY .
\end{equation}
Duality reverses products, so the ring is commutative.
Frobenius reciprocity accounts for the repeated coefficients.
Associativity amounts to $a^2+b^2=an+bm+1$.

\begin{liresult}[Spherical descent {\cite[Proposition~5.19]{LI}}]\label{li:descent}
Every complex fusion category of rank at most three has a
pseudo-unitary Galois conjugate.
\end{liresult}

\begin{theorem}\label{main}
Every rank-three fusion category is spherical for some pivotal
structure and has a pseudo-unitary Galois conjugate. Up to based
isomorphism there are exactly five Grothendieck rings, each with
the indicated unitary model.
\[
\begin{array}{@{}lllccc@{}}
\toprule
\text{Based ring}&\text{Model}&\text{Nonunit classes}&\tau(W_1W_2)&\tau(W_1^3)&\tau(W_4)\\
\midrule
\Z[C_3]&\Vec_{C_3}&g,\ g^{-1}&3&9&1\\
K(1,0,0,0)&\mathrm{SU}(2)_2\ \text{(Ising)}&1,\ 2\text{ (highest weights)}&4&10&4\\
K(1,0,1,0)&\Rep(S_3)&\text{standard, sign}&5&11&5\\
K(1,0,2,0)&\Ad(E_6)&\FPdim X=1+\sqrt3,\ Y^2=\one&6&12&8\\
K(1,1,1,0)&\mathrm{SU}(2)_5^{\rm even}&2,\ 4\text{ (highest weights)}&6&14&6\\
\bottomrule
\end{array}
\]
\end{theorem}

In rank two $\tau(W_3)$ detects categorifiability and identifies the
ring \cite{R2}. In rank three $\tau(W_4)$ does both
(Corollary~\ref{recognition}).

Ostrik classified rank-three fusion categories admitting a
pivotal structure up to tensor equivalence
\cite[Theorem~1.1]{OstrikRank3}. Sphericality removes this hypothesis.
We derive the rings independently of the tensor classification.
Lemma~\ref{li:descent} reduces the problem to the pseudo-unitary
case, where the global and Frobenius--Perron dimensions agree.
There the summands of the induced unit give a lower bound on the
mass at twist one, which constrains the variance of the real parts
of the twists (Lemma~\ref{li:variance}).

If $X^*=Y\ne X$, put $u=\FPdim X=\FPdim Y$. As $X^2$ has no unit,
$u^2$ is a multiple of $u$, so $u$ is integral. Now $XY$ has one unit,
so $u$ divides one. This gives the pointed row, which is pseudo-unitary.
Henceforth all simples are self-dual.

\section{Spherical descent and a dimension bound}\label{sec:descent}
Put $u=\FPdim X$, $v=\FPdim Y$ and $D=1+u^2+v^2$.
Pass to the conjugate in Lemma~\ref{li:descent}. It has a canonical
spherical structure with positive dimensions
\cite[Proposition~8.23]{ENO}. Transporting this structure back
gives sphericality of the original category. We will show that
\begin{equation}\label{bound}
                              D<16 .
\end{equation}

For a character $\chi$ of the ring let $f_\chi=\sum_U|\chi(U)|^2$
be its formal codegree, with $U$ ranging over the simples.
Put $P=\sum_\chi f_\chi^{-2}$ and let $M_2$ be the second
moment of the central twists, assigning to each simple $W$ of
the Drinfeld center the mass $(\dim W/D)^2$. In terms of
second Frobenius--Schur indicators we have
$DM_2=1+u\nu_2(X)+v\nu_2(Y)$
\cite[Theorem~4.1]{NgSExponents}.

\begin{liresult}[Twist variance {\cite[Proposition~6.22, (6.25) and proof]{LI}}]\label{li:variance}
In a positive spherical category of rank three with all simples
self-dual, $P$ is the mass at twist one contributed by the induced
unit, the image of $\one$ under the right adjoint of the forgetful
functor from the center. We have
\[
 2(1-1/D)^2\le(1-P)(3+M_2-4/D),
\]
\begin{equation}\label{variance}
 \frac{(D-1)(D-9)}{D+3}\le DM_2-1\le u+v\le\sqrt{2(D-1)} .
\end{equation}
\end{liresult}

By \eqref{variance}, $D\ge16$ would imply
$\sqrt2\ge\sqrt{D-1}\,(D-9)/(D+3)\ge7\sqrt{15}/19>\sqrt2$.

\subsection*{Recovering the rules}
When $ab>0$, \eqref{rules} gives $a/v+b/u=1$.
If $a+b\ge3$, Cauchy's inequality implies
\[
 u+v\ge(\sqrt a+\sqrt b)^2\ge3+2\sqrt2,\qquad
 D\ge1+(3+2\sqrt2)^2/2>16 .
\]
Hence $a=b=1$ and $m+n=1$, giving the last row up to exchange.

Otherwise exchange $X,Y$ if necessary so that $b=0$. Then $a(a-n)=1$ gives $a=1,n=0$.
Thus $Y$ is invertible, $u^2=2+mu$ and $D=2+u^2$.
Here we can use the same variance estimate with the exact
contribution of the induced unit at twist one.
The character $(1,0,-1)$ has codegree two. The other two
codegrees $4+mu,4+m(m-u)$ have product $2(m^2+8)$
and reciprocal sum $1/2$. Thus $P=\sum_\chi f_\chi^{-2}=1/2-1/(m^2+8)$.
Substituting this value of $P$ in the first inequality of
Lemma~\ref{li:variance} and using $DM_2\le2+u$ and $u^2=2+mu$ gives
\[
                     (m^3-m^2-10)u\le28.
\]
For $m\ge3$ the factor is at least eight and
$u\ge(3+\sqrt{17})/2>7/2$. Hence $m\le2$.

The remaining three rings are distinguished by $m$.

\section{Realizations and the sharp bound}
The pointed and group representation rules are immediate.
For the unitary categories $\mathrm{SU}(2)_r$
\cite[\S2]{EvansJones} the labels in $i\otimes j$ run in steps of
two from $|i-j|$ to $\min(i+j,2r-i-j)$. This checks both stated
levels directly \cite[\S3.3]{LPR}. For the principal graph of the $E_6$
subfactor \cite{BN}, \cite[Theorem~A]{EIP}, order the even vertices as $\one,X,Y$.
The incidence matrix from even to odd vertices is
\[
 B=\begin{pmatrix}1&0&0\\1&1&1\\0&1&0\end{pmatrix},\qquad
 BB^{\mathsf t}-I=\begin{pmatrix}0&1&0\\1&2&1\\0&1&0\end{pmatrix}.
\]
Two steps tensor by the basic bimodule and then its dual.
The first row of $BB^{\mathsf t}$ shows that their product is
$\one+X$. Thus the second matrix is fusion by $X$.
Multiplying $Y=X^2-\one-2X$ by $Y$ gives $Y^2=\one$, completing
$K(1,0,2,0)$ and the proof of Theorem~\ref{main}.

\begin{corollary}
In rank three $D\le 6+2\sqrt3$, with equality precisely for $K(1,0,2,0)$.
The only irreducible polynomial $\prod_\chi(t-f_\chi)$ is
$t^3-14t^2+49t-49$.
\end{corollary}
\begin{proof}
In the pointed ring $f_\chi=\sum_U|\chi(U)|^2=3$. In the near-group rows
$K(1,0,m,0)$ the character with $Y=-1$ contributes $2$, and the
other two codegrees are $4+mu$ for the two roots of $u^2=2+mu$.
Thus the three maximal values are $4,6,6+2\sqrt3$ in order.
In the last row the eigenvalues of multiplication by
$\one+X^2+Y^2=3\one+2X+Y$ are the three codegrees.
Taking the characteristic polynomial gives the asserted cubic,
irreducible modulo two. It is increasing above nine and takes
the value $5+2\sqrt3$ at $6+2\sqrt3$. This proves both assertions.
\end{proof}

\begin{corollary}
For every spherical structure in rank three, all self-dual simples
have second Frobenius--Schur indicator one except possibly $X$ in
$K(1,0,0,0)$, where both signs occur.
\end{corollary}
\begin{proof}
Let $j$ denote the pivotal structure. If a self-dual simple $U$
occurs once in $B=XX^*$, its second indicator is one.
Indeed $b=j_X\otimes1_{X^*}:B\to B^*$ satisfies $b^*j_B=b$
since $j_X^*j_{X^*}=1$. For any inclusion $i:U\to B$ the
restriction $f=i^*bi$ is an isomorphism by multiplicity one
and satisfies $f^*j_U=f$. Hence $f^{-1}$ is fixed by
$h\mapsto j_U^{-1}h^*$ on $\operatorname{Hom}(U^*,U)$,
whose trace is $\nu_2(U)$ \cite[Definition~3.1]{NgSIndicators}.

In the pointed case only the unit is self-dual. By \eqref{rules}
the argument leaves only $X$ in the Ising and $E_6$ rings.
For $E_6$ both nonunits occur in $XX^*$, so every tensor
automorphism of the identity is trivial. Thus the pivotal structure
is unique and we may compute the integer indicators in the positive
conjugate. There $D>9$ gives $DM_2>1$ by \eqref{variance},
whereas $\nu_2(X)=-1$ would give $DM_2=2-u<0$.

In the Ising case the grading character acts by $-1$ on $X$ alone.
Twisting $j$ by this character preserves sphericality since all
simples are self-dual. It reverses the signs of both the dimension
and the indicator of $X$.

Both indicator signs occur even with positive dimensions as the
category varies. In $\operatorname{TY}(C_2,\chi,\lambda)$ take
$\chi(g,g)=-1$ for the generator $g$ and $\lambda=\pm1/\sqrt2$.
Then $\nu_2(X)=\operatorname{sgn}\lambda$
\cite[\S3.1 and Theorem~3.4]{Shimizu}.
\end{proof}

\subsection*{Recognizing a table}
\begin{corollary}\label{recognition}
A rank-three fusion ring is categorifiable over $\C$ if and only if
$\tau(W_1W_2)\le6$, or equivalently $\tau(W_4)\le8$.
In the latter test the value also identifies the row in
Theorem~\ref{main}. Every other ring has $\tau(W_4)\ge12$.
\end{corollary}
\begin{proof}
The dual-pair argument of Section~1 uses only the positive
dimension character \cite[Proposition~3.3.6]{EGNO}, so gives
$\Z[C_3]$ even without categorifiability.
In the self-dual case \eqref{rules} gives
\[
 \tau(W_1W_2)=3+a+b+m+n,\qquad
 \tau(W_4)=3+a^2+b^2+m^2+n^2 .
\]
Indeed $\tau(U^4)$ is the squared length of $U^2$. Also
$\tau(W_1^3)$ is the sum of all structure constants, here
$7+3(a+b)+m+n$. This proves the table.

If $ab=0$, exchange the variables if needed to get $K(1,0,m,0)$.
The tests give $4+m$ and $4+m^2$, respectively. If $a=b=1$,
associativity gives the last row up to exchange. Otherwise, with
$a,b>0$, put $s=a^2+b^2\ge5$. Cauchy's inequality gives
\[
 m^2+n^2\ge\frac{(an+bm)^2}{s}=\frac{(s-1)^2}{s}>s-2 .
\]
Thus $m^2+n^2\ge s-1\ge4$, giving $\tau(W_4)\ge2s+2\ge12$
and $a+b+m+n\ge3+2$.
The bound twelve is attained by $K(2,1,0,2)$.
\end{proof}

Consider tests that use the unit coefficient of one product
of power sums. The least total degree is three for deciding
categorifiability and four for also identifying the ring when
the answer is affirmative. Through degree two the values depend only on
duality. In degree three, $W_1W_2$ agrees on the last two rows,
and $W_3$ gives three on rows one and four. While $W_1^3$
separates the five, $K(1,0,4,0)$ also gives fourteen.

\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work (Grant~12471031).

\end{document}